\documentclass[11pt,reqno,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb}
\usepackage[a4paper,textwidth=162mm,textheight=249mm,centering]{geometry}
\usepackage{microtype,xcolor}
\definecolor{ink}{RGB}{18,68,101}
\usepackage[colorlinks=true,allcolors=ink,pdfauthor={},
  pdftitle={Self-extensions of simple modules for symmetric groups}]{hyperref}
\newtheorem*{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newcommand{\Sn}{\mathfrak S}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\varphi}
\newcommand{\te}{\widetilde e}
\newcommand{\tf}{\widetilde f}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\im}{im}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Self-extensions for symmetric groups]{Self-extensions of simple modules for symmetric groups}
\date{}
\begin{document}
\begin{abstract}
We give a proof of the Kleshchev--Martin conjecture. The action of the
centre on a self-extension determines a rational function. In a minimal
counterexample this function has exactly one pole. Induction at a
neighbouring residue creates a second pole, which allows us to construct
a smaller counterexample.
\end{abstract}
\maketitle

\begin{theorem}
Let $K$ be a field of characteristic different from $2$ and let $n\geq 0$.
For every simple $K\Sn_n$-module $D$ we have $\Ext^1_{K\Sn_n}(D,D)=0$.
\end{theorem}

Equivalently, every short exact sequence $0\to D\to X\to D\to0$ splits.
This is the Kleshchev--Martin conjecture. For partial results see
Geranios--Kleshchev--Morotti \cite{GKM} and Morotti \cite{Mo}.
The hypothesis on the characteristic is necessary. In characteristic $2$
the parity map $\Sn_n\to\mathbb F_2\subseteq (K,+)$ is nonzero for
$n\geq2$ and gives a class in
$\Ext^1_{K\Sn_n}(K,K)\simeq\Hom_{\mathrm{grp}}(\Sn_n,(K,+))$.

Maschke's theorem settles characteristic zero. In characteristic $p>2$,
James's classification \cite[\S11, Theorem 11.5]{J} gives every simple
$K\Sn_n$-module as $K\otimes_{\mathbb F_p}D_0$ for an absolutely simple
$\mathbb F_p\Sn_n$-module $D_0$. For any field extension $L/\mathbb F_p$,
write $D_L=L\otimes_{\mathbb F_p}D_0$. Then
\[
 \Ext^1_{L\Sn_n}(D_L,D_L)\simeq
 L\otimes_{\mathbb F_p}\Ext^1_{\mathbb F_p\Sn_n}(D_0,D_0).
\]
Indeed, use a resolution by finitely generated free modules and the
exactness of scalar extension. Thus vanishing over $k=\overline{\mathbb F_p}$
implies vanishing over $\mathbb F_p$, hence over $K$.
We work over $A_n=k\Sn_n$, with $A_0=k$.
All modules are finite-dimensional left modules.

\section{The branching rules we need}

\subsection*{Counting nodes}
The simple $A_n$-modules are labelled by $p$-regular partitions $\lambda$
of $n$, meaning that no positive part occurs $p$ or more times. We write
$D^\lambda$ for the simple head of the Specht module $S^\lambda$.
A node in row $r$ and column $s$ has residue $s-r$ in $I=\mathbb Z/p\mathbb Z$.
We regard $I$ as the prime subfield of $k$.

For each $i\in I$, read the removable and addable $i$-nodes from bottom
to top, writing $-$ and $+$, respectively. Repeatedly erase adjacent
pairs $-+$. The remaining minuses are the \emph{normal} nodes and the
remaining pluses the \emph{conormal} nodes. Denote their numbers by
$\eps_i$ and $\ph_i$, respectively. The reduced word consists of
$\ph_i$ pluses followed by $\eps_i$ minuses.
For example, take $p=3$ and $\lambda=(3,2)$. The removable nodes
$(2,2),(1,3)$ have residues $0,2$ and the addable nodes
$(3,1),(2,3),(1,4)$ have residues $1,1,0$. The words for $0,1,2$
are therefore $-+$, $++$, $-$. Only $(1,3)$ is normal, since the
two signs of residue $0$ cancel.

Write $\te_i$ for removal of the lowest normal $i$-node and $\tf_i$
for addition of the highest conormal $i$-node, when defined.
They preserve $p$-regularity and are partial inverses
\cite[\S2.3]{GKM}. In the reduced word $\tf_i$ changes the last plus
to a minus, so it increases $\eps_i$ by one and decreases $\ph_i$ by
one. The operation $\te_i$ does the reverse. We also write
$\te_i D^\lambda=D^{\te_i\lambda}$ and similarly for $\tf_i$.

Let $d_i$ count all nodes of residue $i$. We evaluate these counts
on $\lambda$ or on $D^\lambda$. They satisfy the integer identities
\begin{equation}\label{counts}
 h_i:=\ph_i-\eps_i=\mathbf 1_{i=0}-2d_i+d_{i-1}+d_{i+1},
 \qquad \sum_{i\in I}h_i=1.
\end{equation}
Cancellations preserve $h_i$. The empty partition has just one
addable node, of residue $0$. Adding a $j$-node $(r,s)$ changes its
sign from $+$ to $-$. For its neighbours use the old row lengths,
with $\lambda_0=\infty$ and missing rows of length zero.
\begin{itemize}
\item For $j-1$, if $\lambda_{r+1}=s-1$, then $(r+1,s)$ becomes
addable. Otherwise $(r,s-1)$ ceases to be removable.
\item For $j+1$, if $\lambda_{r-1}=s$, then $(r-1,s)$ ceases
to be removable. Otherwise $(r,s+1)$ becomes addable.
\end{itemize}
Thus $h_j$ drops by two, $h_{j-1}$ and $h_{j+1}$ each increase by
one and all other $h_i$ stay fixed. This proves \eqref{counts} by induction.

If $\nu$ is obtained from $\lambda$ by adding a $j$-node and
$i=j\pm1$, then
\begin{equation}\label{change}
 \ph_i(\nu)\ge\ph_i(\lambda),\qquad
 \eps_i(\nu)\ge\eps_i(\lambda)-1 .
\end{equation}
Indeed, scan the word from left to right, matching each plus to the
most recent unmatched minus if possible. Inserting a plus or deleting a
minus cannot increase the number of unmatched minuses waiting at any
subsequent sign. Thus every previously unmatched plus stays unmatched.
The second inequality follows since $h_i$ increases by one.

\subsection*{Restriction and induction}
The Jucys--Murphy elements and their central polynomial are
\[
 J_r=\sum_{s<r}(s\,r), \qquad C_n(u)=\prod_{r=1}^n(u-J_r),\qquad C_0(u)=1 .
\]
Conjugation by $\Sn_{r-1}$ permutes the terms of $J_r$. Hence $J_r$
commutes with $A_{r-1}$ and in particular with all earlier $J_s$.
For $s_r=(r\,\,r+1)$ we have
\begin{equation}\label{jm}
 J_{r+1}=s_rJ_rs_r+s_r .
\end{equation}
In particular $s_rJ_r=J_{r+1}s_r-1$ and
$s_rJ_{r+1}=J_rs_r+1$. Thus $s_r$ commutes with both $J_r+J_{r+1}$
and $J_rJ_{r+1}$, hence with $(u-J_r)(u-J_{r+1})$. It commutes with
the remaining factors as well, so all coefficients of $C_n(u)$ are central.

For an $A_n$-module $M$, let $E_iM$ be the generalized $i$-eigenspace
of $J_n$ on restriction to $A_{n-1}$, with $E_i=0$ for $n=0$.
On $A_{n+1}\otimes_{A_n}M$ let
\[
 T(g\otimes x)=gJ_{n+1}\otimes x.
\]
This is an $A_{n+1}$-endomorphism since $J_{n+1}$ commutes with $A_n$.
Let $F_iM$ be its generalized $i$-eigenspace. The $E_i$ and $F_i$
are exact, since restriction and induction are exact and taking a
generalized eigenspace is exact by primary decomposition.

We spell out why these are the usual $i$-restriction and $i$-induction
functors. For restriction this is \cite[\S2.2, after Lemma 2.5]{BK}.
For induction use Frobenius reciprocity. For any $A_{n+1}$-module $N$,
the isomorphism
\[
 \Hom_{A_{n+1}}(A_{n+1}\otimes_{A_n}M,N)
 \ \xrightarrow{\ \sim\ }\ \Hom_{A_n}(M,N\!\downarrow_{A_n}),
 \qquad f\longmapsto \bigl(x\mapsto f(1\otimes x)\bigr)
\]
takes precomposition by $T$ to postcomposition by $J_{n+1}$, since
$f(J_{n+1}\otimes x)=J_{n+1}f(1\otimes x)$. Taking generalized
$i$-eigenspaces on both sides gives
$\Hom_{A_{n+1}}(F_iM,N)\simeq\Hom_{A_n}(M,E_iN)$.
Indeed, on the left these are the maps vanishing on all other
eigensummands, and on the right they are the maps with image in $E_iN$.
Thus $F_i$ is the usual $i$-induction by uniqueness of the left
adjoint \cite[Lemma 2.19]{GKM}. Summing over $i\in I$ gives ordinary
restriction and induction \cite[Lemma 2.5]{BK}.

Here are the standard branching results in the form we use. See
Kleshchev \cite[Lemma 8.2.2(ii), Theorems 8.3.2, 11.2.10 and 11.2.11]{K}
and \cite[\S2.5, Lemmas 2.19--2.21]{GKM}.
\begin{itemize}
\item Iterating either functor $r$ times gives $r!$ copies of a
single functor, called its \emph{divided power}. There are natural
isomorphisms \cite[Lemma 5.13]{CR}
\[
 E_i^r\simeq (E_i^{(r)})^{\oplus r!},\qquad
 F_i^r\simeq (F_i^{(r)})^{\oplus r!}.
\]
The functors $E_i^{(r)}$ and $F_i^{(r)}$ are exact and adjoint in
both directions. No division by $r!$ is involved, even when $r\ge p$.
The zeroth powers are the identity.
\item For a simple $D$, the largest $a,b$ with $E_i^aD\ne0$, $F_i^bD\ne0$
are $a=\eps_i(D)$ and $b=\ph_i(D)$. At these maxima the divided
powers give simple modules
\[
 E_i^{(a)}D=\te_i^aD,\qquad F_i^{(b)}D=\tf_i^bD .
\]
\item For $1\le r\le b$, the module $P=F_i^{(r)}D$ has simple head
and simple socle, both isomorphic to $L=\tf_i^rD$. Writing $[P:L]$
for the multiplicity of $L$ as a composition factor, we have
\begin{equation}\label{enddim}
 \dim_k\End(P)=[P:L]=\binom{b}{r}.
\end{equation}
\end{itemize}

On a simple module $D$ the central polynomial $C_n$ acts by
\begin{equation}\label{character}
 \chi_D(u)=\prod_{i\in I}(u-i)^{d_i(D)}.
\end{equation}
This is clear for $n=0$. For $n>0$ choose $i$ with
$E_iD\ne0$ and put $a=\eps_i(D)$. By definition, $E_i^aD$
is the joint generalized $i$-eigenspace for $J_{n-a+1},\ldots,J_n$.
These commuting operators have a common eigenvector there, obtained
by taking successive kernels of $J_s-i$. On this
vector the first $n-a$ factors of $C_n$ give $\chi_{\te_i^aD}$ by
induction, since $E_i^aD$ is a sum of copies of $\te_i^aD$. The last
$a$ factors give $(u-i)^a$. This proves \eqref{character} by Schur's lemma.

\subsection*{The central polynomial under induction}
On iterated induction, identify the ambient module with
$A_{n+r}\otimes_{A_n}M$ by multiplying the group algebra factors.
For example, the map $g\otimes(h\otimes x)\mapsto gh\otimes x$
takes right multiplication by $J_{n+1}$ on $h$ to right multiplication
by $J_{n+1}$ on $gh$.
In general, $F_i^rM$ is the joint generalized $i$-eigenspace of the commuting
operators $T_s$ given by right multiplication by $J_{n+s}$ for
$1\le s\le r$. Indeed, induction is exact and so preserves the kernels
defining the earlier generalized eigenspaces. In particular $T_1$ on
$F_i^rM$ is $F_i^{r-1}(T|_{F_iM})$. Centrality allows us to move
$C_{n+r}(u)$ to the right of the first tensor factor. Its factor $C_n(u)$
then acts on $M$, since $g C_n(u)\otimes x=g\otimes C_n(u)x$. Applying functors coefficientwise, we get
\begin{equation}\label{product}
 C_{n+r}(u)|_{F_i^rM}
 = F_i^r\big(C_n(u)|_M\big)\prod_{s=1}^r(u-T_s).
\end{equation}
All factors on the right commute. Indeed, each $J_{n+s}$ commutes
with $A_n$, and the $J_{n+s}$ commute with one another.

\begin{lemma}\label{generate}
Let $D$ be a simple $A_n$-module, $1\le r\le\ph_i(D)$ and
$P=F_i^{(r)}D$. The coefficients of $C_{n+r}(u)$ acting on $P$
generate $\End_{A_{n+r}}(P)$ as a $k$-algebra.
\end{lemma}
\begin{proof}
We use Chuang--Rouquier \cite[\S\S5.2.2 and 7.1.1]{CR}. Their $E$
is our $F_i$, their $h_+(D)$ is $b=\ph_i(D)$, and their polynomial
generators $X_s$ act by our $T_s$. One can equivalently use the
shifted variables $T_s-i$, since a common shift preserves the algebra
of symmetric polynomials. These statements pass from $\mathbb F_p$
to $k$ because $D$ is defined over $\mathbb F_p$ and generalized
eigenspaces, endomorphism algebras and their centres are given by
linear equations.

By \cite[Proposition 5.20(c) and \S3.3.1]{CR}, the centre of
$\End(F_i^rD)$ is the image of the symmetric polynomials in
$T_1,\ldots,T_r$ and has dimension $\binom{b}{r}$. To see why this
gives the full endomorphism algebra on one summand, write
\[
 \End(F_i^rD)\simeq\operatorname{Mat}_{r!}\bigl(\End(P)\bigr).
\]
A central element commutes with each matrix unit, so it is diagonal
with identical entries. Taking one diagonal entry embeds the centre in
$\End(P)$. By \eqref{enddim} both spaces have dimension $\binom{b}{r}$,
so the map is onto, as in \cite[Remark 5.22]{CR}.

The elementary symmetric polynomials generate all symmetric polynomials.
Up to signs they are the coefficients of $\prod_s(u-T_s)$.
By \eqref{product} on $F_i^rD$ we obtain these by dividing $C_{n+r}(u)$
by the monic scalar polynomial $\chi_D(u)$. This division expresses
each coefficient of the quotient in terms of those of $C_{n+r}$.
Taking a diagonal entry proves the lemma.
\end{proof}

\section{How the centre detects a self-extension}

Fix an exact sequence
\begin{equation}\label{extension}
 0\longrightarrow D\xrightarrow{\iota}X\xrightarrow{\pi}D
 \longrightarrow0,\qquad t=\iota\pi ,
\end{equation}
with $D$ simple. Then $t\ne0$ and $t^2=0$. If $z\in Z(A_n)$ acts on
$D$ as $\alpha$, then $z-\alpha$ maps $X$ into $\iota(D)$ and kills
$\iota(D)$. The induced map $X/\iota(D)\to\iota(D)$ is scalar by
Schur's lemma, so $z-\alpha$ acts as a multiple of $t$.

Use a $k$-linear section of $\pi$ to identify $X$ with $D\oplus D$,
with $\iota$ the first inclusion and $\pi$ the second projection.
Applying the preceding observation to each coefficient gives a unique
rational function $c_X(u)$ such that
\begin{equation}\label{function}
  C_n(u)|_X=\chi_D(u)\bigl(1+t\,c_X(u)\bigr)
 =\chi_D(u)\begin{pmatrix}1&c_X(u)\\0&1\end{pmatrix} .
\end{equation}
The entries act by scalars on $D$. The first equality defines $c_X$
independently of the chosen section. We always use the maps in
\eqref{extension} or their images under the functor in question.
Since $C_n$ is monic, $\chi_D c_X$ is a polynomial of degree $<n$.
Thus $c_X$ vanishes at infinity and, if nonzero, has a finite pole.
If \eqref{extension} splits then $c_X=0$. The next result gives
a converse under a hypothesis on restriction.

\begin{prop}\label{detect}
Suppose $a=\eps_i(D)>0$ and applying $E_i^{(a)}$ to
\eqref{extension} gives a split sequence. Then $c_X$ has no pole
away from $i$. If \eqref{extension} itself is nonsplit, then
$c_X$ has a pole at $i$ and $\ph_i(D)>0$.
\end{prop}
\begin{proof}
Put $U=E_i^{(a)}D$. Then $E_i^aX\simeq(U\oplus U)^{\oplus a!}$,
so $C_{n-a}$ acts on this space by $\chi_U$. Since
$\chi_D(u)=(u-i)^a\chi_U(u)$, cancelling $\chi_U(u)$ in
\eqref{function} gives
\[
 \prod_{s=n-a+1}^n(u-J_s)
    =(u-i)^a\bigl(1+E_i^a(t)c_X(u)\bigr)
    \quad\text{on }E_i^aX .
\]
By exactness $\im E_i^a(t)\simeq E_i^aD\ne0$. After subtracting
$(u-i)^a$ times the identity, take a nonzero matrix entry of $E_i^a(t)$.
We see that $(u-i)^a c_X(u)$ is a polynomial.

Now suppose \eqref{extension} is nonsplit. We show that the coefficients
of $C_n$ cannot all act by scalars on $X$. Put $P=F_i^{(a)}U$. Its head is $D$ since
$\tf_i^a U=D$. By adjunction and the splitting hypothesis,
\[
 \Hom_{A_n}(P,X)\simeq\Hom_{A_{n-a}}(U,U\oplus U)\simeq k^2.
\]
Since $P$ has simple head $D$, the maps into $\iota(D)$ form a
one-dimensional subspace. Choose $f$ outside it. Then $\pi f$ is
onto. If $\im f$ met $\iota(D)$ trivially, $\pi$ would map
$\im f$ isomorphically to $D$, splitting \eqref{extension}. Thus
$\im f$ contains the simple kernel $\iota(D)$, and $f$ is onto.
In particular $[P:D]\ge2$. As $\ph_i(U)=a+\ph_i(D)$,
\eqref{enddim} gives $\binom{a+\ph_i(D)}a\ge2$, hence $\ph_i(D)>0$.

For any module $M$ we have $\dim\Hom(P,M)\le[M:D]$. Indeed, apply
the left exact functor $\Hom(P,-)$ along a composition series.
For a simple factor $S$, the dimension of $\Hom(P,S)$ is one if
$S\simeq D$ and zero otherwise. Thus the map
\[
 \End(P)\longrightarrow\Hom(P,X),\qquad g\longmapsto fg
\]
has kernel $\Hom(P,\ker f)$ and hence rank at least
\[
 \dim\End(P)-[\ker f:D]=[P:D]-[\ker f:D]=[X:D]=2 .
\]
If $c_X=0$, the coefficients of $C_n$ act by scalars on $X$.
But by Lemma~\ref{generate} every $g\in\End(P)$ is the action of
a polynomial $z$ in these coefficients. Then $fg=fz|_P=z|_Xf$
belongs to $kf$, contradicting the rank bound.
Thus $c_X\ne0$ and its only pole is $i$.
\end{proof}

\section{Induction at a neighbouring residue}

We will show that induction creates a pole at a neighbour $j$ of $i$.
The link between these two residues comes from the shifts $u-1$ and
$u+1$ in the following identity.

\begin{lemma}\label{resolvent}
Let $\rho_n:A_{n+1}\to A_n$ keep the permutations fixing $n+1$ and
send all others to zero. Over $k(u)$ we have
\begin{equation}\label{formula}
 Q_n(u):=\rho_n\bigl((u-J_{n+1})^{-1}\bigr)
       =\frac{C_n(u)^2}{u\,C_n(u-1)C_n(u+1)} .
\end{equation}
\end{lemma}
\begin{proof}
For $n\ge1$ put $s=(n\,\,n+1)$, $A=(u-J_n)^{-1}$ and $B=(u-J_{n+1})^{-1}$.
These inverses exist over $k(u)$ by the minimal polynomial.
By \eqref{jm}, $(u-J_{n+1})s=s(u-J_n)-1$. Multiplying on the left by
$B$ and on the right by $A$ gives $Bs=sA+BA$. Multiply on the right
by $s$ and use $AB=BA$ to get
\[
 B=sAs+A(Bs)=sAs+AsA+A^2B
\]
as in \cite[Eq.~(3.4)]{MR}. The projection $\rho_n$ is an $A_n$-bimodule
map, so $\rho_n(AsA)=0$. For $g\in\Sn_n$, the conjugate $sgs$ fixes
$n+1$ precisely when $g$ fixes $n$, in which case $sgs=g$. Thus
$\rho_n(sAs)=\rho_{n-1}(A)$ and
\[
 (1-A^2)Q_n=Q_{n-1},\qquad
 Q_n=\frac{(u-J_n)^2}{(u-1-J_n)(u+1-J_n)}\,Q_{n-1}.
\]
Iterating from $Q_0=1/u$ gives \eqref{formula}.
\end{proof}

\goodbreak
\begin{prop}\label{neighbour}
Suppose $c_X$ has exactly one pole, at $i$. Let $j=i\pm1$ with
$\eps_j(D)=0$, and put $m=\ph_j(D)$. Then $m>0$ and for
$Y=F_j^{(m)}X$ the function $c_Y$ has poles at both $i$ and $j$.
\end{prop}
\begin{proof}
\emph{The pole forces a nonzero power of $T-j$.}
From \eqref{formula}, \eqref{function} and $t^2=0$ we get
\begin{equation}\label{action}
 Q_n(u)|_X=
 \frac{\chi_D(u)^2}{u\,\chi_D(u-1)\chi_D(u+1)}
 \Bigl(1+t\bigl(2c_X(u)-c_X(u-1)-c_X(u+1)\bigr)\Bigr).
\end{equation}
At $u=j$ the exponent of $u-j$ in the scalar fraction is
\[
 2d_j-\mathbf 1_{j=0}-d_{j-1}-d_{j+1}=-h_j=-m
\]
by \eqref{counts}. The term $\mathbf 1_{j=0}$ comes from the factor
$u$ in the denominator. The function $c_X(u)$ is regular at $j$,
and exactly one of $j-1,j+1$ equals $i$ since $p>2$. Thus precisely
one of the two shifted terms has a pole at $j$, also when $p=3$.
If $c_X$ has pole order $r$ at $i$, the coefficient of $(u-j)^{-m-r}$
in \eqref{action} is therefore a nonzero multiple of $t$.
In particular some matrix entry has pole order $>m$.

On the other hand, extending scalars to $k(u)$, the action of $Q_n(u)$
on $X$ is the composite
\[
 X \xrightarrow{x\mapsto1\otimes x} A_{n+1}\otimes_{A_n}X
 \xrightarrow{(u-T)^{-1}} A_{n+1}\otimes_{A_n}X
 \xrightarrow{g\otimes x\mapsto\rho_n(g)x} X .
\]
The last map is well defined by right $A_n$-linearity of $\rho_n$,
and the middle map is right multiplication by $(u-J_{n+1})^{-1}$
on the first factor. Only the generalized $j$-eigenspace $F_jX$
can contribute a pole at $j$, since $j-T$ is invertible on every
other generalized eigenspace. On $F_jX$ the operator $T-j$ is
nilpotent, so the geometric series terminates and gives
\[
 (u-T)^{-1}=\sum_{s\ge0}\frac{(T-j)^s}{(u-j)^{s+1}} .
\]
The first and last arrows are independent of $u$, so they cannot
increase pole orders. If $F_jX=0$, the composite would be regular at
$j$. Thus $F_jX\ne0$, whence $F_jD\ne0$ by exactness and $m>0$.
Also $f:=(T-j)^m|_{F_jX}\ne0$, since otherwise every term with $s\ge m$
would vanish, giving pole order at most $m$.

\smallskip
\noindent\emph{The power stays nonzero under further induction.}
Choose a simple submodule $L$ of $\im f$. In the exact sequence
$0\to F_jD\to F_jX\to F_jD\to0$, either $L$ lies in the first copy
of $F_jD$ or it embeds in the quotient. By the socle rule
$L\simeq\tf_jD$, so $\ph_j(L)=m-1$. Exactness gives
\[
 0\ne F_j^{m-1}L\ \subseteq\ \im(F_j^{m-1}f).
\]
Thus $(T_1-j)^m=F_j^{m-1}f\ne0$ on $F_j^mX$ by the description of
$T_1$ before \eqref{product}. For $m=1$ the functor $F_j^{m-1}$ is the identity.

\smallskip
\noindent\emph{The induced extension has a pole at $j$.}
Write $Y=F_j^{(m)}X$ with the induced maps.
Its simple constituent is $D'=F_j^{(m)}D$, so
$\chi_{D'}(u)=(u-j)^m\chi_D(u)$. By naturality, on $F_j^mX\simeq
Y^{\oplus m!}$ the map $\tau=F_j^m(t)$ is the direct sum of $m!$ copies
of $t_Y=F_j^{(m)}(\iota)F_j^{(m)}(\pi)$. Applying \eqref{function} on
each copy of $Y$, and on $X$ before induction, gives
\[
 C_{n+m}(u)|_{F_j^mX}=\chi_{D'}(u)(1+\tau c_Y(u)),\qquad
 F_j^m(C_n(u)|_X)=\chi_D(u)(1+\tau c_X(u)).
\]
Substitute into \eqref{product} and use $(1+\tau c_X)^{-1}=1-\tau c_X$.
We obtain
\begin{equation}\label{induced}
 \prod_{s=1}^m(u-T_s)=(u-j)^m\bigl(1+\tau(c_Y(u)-c_X(u))\bigr).
\end{equation}
Since $\im\tau\simeq F_j^mD\ne0$, \eqref{induced} shows that
$(u-j)^m(c_Y-c_X)$ is a polynomial. Hence $c_Y$ retains the pole at $i$.

If $c_Y$ were regular at $j$, this polynomial would be divisible by
$(u-j)^m$ since $c_X$ is regular there. Its degree is $<m$ since both
functions vanish at infinity. Thus it would vanish, leaving
$\prod_{s=1}^m(u-T_s)=(u-j)^m$. The $T_s$ commute, so substitution
of $u=T_1$ gives $(T_1-j)^m=0$, a contradiction. We work on $F_j^mX$
throughout this substitution. No $T_s$ needs to preserve a summand $Y$.
\end{proof}

\section{Proof of the theorem}

Suppose there is a nonsplit sequence \eqref{extension} and take $n$
minimal. Then $n>0$. Choose $i$ with $a=\eps_i(D)>0$, which exists
since restriction to $A_{n-1}$ is nonzero. The extension $E_i^{(a)}X$
splits by minimality, as $E_i^{(a)}D$ is simple. Proposition~\ref{detect}
shows that $c_X$ has exactly one pole, at $i$, and that $\ph_i(D)\ge1$.
Two residues with normal nodes would force two different unique poles.
Thus $\eps_s(D)=0$ for $s\ne i$, recovering \cite[Theorem C]{Mo}.

By \eqref{counts} the total number of conormal nodes is $a+1$.
At least one has residue $i$. Choose $j$ from the two
distinct neighbours $i-1,i+1$ so that $m=\ph_j(D)$ is minimal. Then
\[
 2m\le\ph_{i-1}(D)+\ph_{i+1}(D)\le a+1-\ph_i(D)\le a .
\]
By Proposition~\ref{neighbour}, $m>0$ and $c_Y$ has a pole at $j$
for $Y=F_j^{(m)}X$.

Put $D'=F_j^{(m)}D$ and $b=\eps_i(D')$. By \eqref{change}, each
of the $m$ additions of residue $j$ lowers $\eps_i$ by at most one, so
$b\ge a-m\ge m>0$. Now set
\[
 Z=E_i^{(b)}Y,\qquad D''=E_i^{(b)}D'.
\]
If $Z$ were split, Proposition~\ref{detect} applied to $Y$ would allow a
pole of $c_Y$ only at $i$. Thus $Z$ is a nonsplit self-extension of
the simple module $D''$. Its degree is $n+m-b\le n$. When $b=m$ this
is still $n$, so we restrict once more to obtain a strict decrease.

Maximal $j$-induction gives $\ph_j(D')=0$ and $\eps_j(D')=m$.
Reading \eqref{change} backwards shows that removing $i$-nodes
cannot increase $\ph_j$. Hence $\ph_j(D'')=0$. Each of the $b$
removals decreases $h_j$ by one, so
\[
 -\eps_j(D'')=h_j(D'')=h_j(D')-b=-m-b .
\]
Put $c=\eps_j(D'')=m+b>0$. If $E_j^{(c)}Z$ were split,
Proposition~\ref{detect} applied to the nonsplit sequence $Z$ would
give $\ph_j(D'')>0$. Thus $E_j^{(c)}Z$ is a nonsplit self-extension
of the simple module $E_j^{(c)}D''$ in degree
\[
 0\le n+m-b-c=n-2b<n ,
\]
contradicting minimality. \qed


\begin{thebibliography}{GKM}
\bibitem{BK} J. Brundan and A. Kleshchev,
\href{https://pages.uoregon.edu/brundan/papers/durham.pdf}{\emph{Representation theory of symmetric groups and their double covers}},
in \emph{Groups, Combinatorics and Geometry} (Durham, 2001),
World Scientific, 2003, 31--53.
\bibitem{CR} J. Chuang and R. Rouquier,
\emph{Derived equivalences for symmetric groups and
$\mathfrak{sl}_2$-categorification},
Ann. of Math. (2) \textbf{167} (2008), 245--298.
\href{https://annals.math.princeton.edu/wp-content/uploads/annals-v167-n1-p05.pdf}{Full text}.
\bibitem{GKM} H. Geranios, A. Kleshchev and L. Morotti,
\emph{On self-extensions of irreducible modules over symmetric groups},
Trans. Amer. Math. Soc. \textbf{375} (2022), 2627--2676.
\arxiv{2006.12961}.
\bibitem{J} G. D. James, \emph{The Representation Theory of the
Symmetric Groups}, Lecture Notes in Mathematics \textbf{682},
Springer, 1978.
\bibitem{K} A. Kleshchev, \emph{Linear and Projective Representations
of Symmetric Groups}, Cambridge Tracts in Mathematics \textbf{163},
Cambridge University Press, 2005.
\bibitem{Mo} L. Morotti,
\emph{On self-extensions of irreducible modules over symmetric groups,
II}, \arxiv{2505.18316}, 2025.
\bibitem{MR} A. I. Molev and N. Rozhkovskaya,
\emph{Characteristic maps for the Brauer algebra},
J. Algebraic Combin. \textbf{38} (2013), 15--35.
\arxiv{1112.0620}.
\end{thebibliography}
\end{document}